\documentclass[10pt,letterpaper]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{corollary}[theorem]{Corollary}
\title{\textbf{Orientation changes needed to destroy the convex heptagons of a 32-point configuration}}
\author{Yan Pei\\[2pt]\small Department of Economics, Duke University, Durham, NC, USA\\\small\texttt{yan.pei@duke.edu}}
\date{}
\begin{document}
\maketitle
\begin{abstract}
We give a labeled configuration of 32 points in general position whose 196 convex heptagons share four labels. We measure the distance between two configurations by the number of labeled triples with different orientations. Subject to preserving the orientations within the four-point core, the minimum distance at which all 196 original seven-sets cease to be convex is 17. A rational displacement of one point attains the minimum. A weighted certificate proves that every minimizer changes exactly the same 17 triples, all incident with one pair of labels. These signs force a new convex heptagon on a specified seven-set. Hence every core-preserving configuration with no convex heptagon lies at distance at least 18 from the starting configuration.
\end{abstract}

\section{Introduction}\label{sec:introduction}

Seven points form a convex heptagon if all seven are vertices of their convex
hull. Other points of the configuration may lie inside that hull. The
Erd\H{o}s--Szekeres problem asks for the least integer $\mathrm{ES}(7)$ such that
every planar set of that size with no three points collinear contains a convex
heptagon~\cite{ES35}. The classical construction gives 32 points with no seven
in convex position~\cite{ES61}. Whether 33 points always suffice remains open.
Baek and Balko proved the conjectured threshold for decomposable point sets
and gave further extremal constructions~\cite{BB26}. A recent preprint of
Schroeder reports an upper bound of 81 for unrestricted point sets~\cite{Sch26}.

Here we fix the 32-point configuration $P$ specified in Section~\ref{sec:configuration}. It contains
196 convex heptagons, all of which share the four labels $C=\{6,7,10,11\}$.
The common core lets us track the disappearance of the entire original family
while holding its shared four-point order type fixed. Each original heptagon
is then indexed by just three additional labels. A seven-set outside this
family can become convex as the configuration changes, so an exact distance
to the loss of the original family need not measure the distance to a
heptagon-free configuration. This distinction motivates two questions.
How many triple orientations must change before every one of those 196
seven-sets loses a hull vertex? A second question arises even at the smallest
possible distance: can all the original heptagons disappear without a new
one taking their place?

To measure change, we use the labeled order type of a point set, given by the
orientations of its triples~\cite{GP83}. For each three-element label set $t$,
write $\chi_P(t)$ for the orientation in increasing label order. We compare $P$
with a general-position configuration $Q$ on the same labels by the Hamming distance
\[
 D(P,Q)=\bigl|\{t:\chi_P(t)\ne\chi_Q(t)\}\bigr|.
\]
All points may move, subject to preserving the four triple signs on $C$.
This condition fixes the order type induced on the core while allowing its
coordinates to vary. The distance is evaluated at the two endpoints. A related
distinction occurs in work on wiring diagrams, where the number of disagreeing
triple signs and the length of a shortest sequence of braid moves can
differ~\cite{Marc26}. Here the second endpoint ranges over all realizable
configurations satisfying the heptagon constraints.

\paragraph{Result.}
The minimum distance needed to destroy the 196 original heptagons is exactly
17. Every minimizer reverses the same 17 triples, each containing the pair
$\{10,11\}$ (Theorem~\ref{thm:exact-distance}). Moving point 10 alone realizes this minimum, although
the lower bound allows all 32 points to move. At that endpoint the labels
$\{10,11,12,13,16,17,20\}$ form a convex heptagon. Since all minimizers have
the same labeled triple signs, this particular heptagon appears in every one.
Consequently any core-preserving configuration with no convex heptagon at all
lies at distance at least 18 from $P$ (Corollary~\ref{cor:heptagon-free}). Attainment of 18 is a
separate question.

\paragraph{Proof.}
Computational approaches to Erd\H{o}s--Szekeres problems have used orientation
constraints and verifiable satisfiability certificates~\cite{Scheucher23}.
For the distance problem, Section~\ref{sec:proof} combines two kinds of inequality. The first
count changes needed to destroy families of original heptagons. The second use
a five-point determinant identity to exclude inconsistent changes of sign.
A weighted sum proves the lower bound, and an explicit rational endpoint attains
it. At equality the small remaining slack forces some inequalities to be tight.
Their linear consequences, together with the determinant identity, identify
all 17 changed triples.

\section{Configuration and theorem}\label{sec:configuration}

Let $I=\{0,\ldots,31\}$. For a labeled configuration $X=(x_i)_{i\in I}$ of distinct points
in the plane in general position (no three collinear), define the orientation of an
unordered triple $t=\{i,j,k\}$ using its increasing order $i<j<k$:
\[
  \chi_X(t)=\operatorname{sgn}\det(x_j-x_i,x_k-x_i).
\]
For two such configurations, let $\Delta(X,Y)=\{t\in\binom I3:\chi_X(t)\ne\chi_Y(t)\}$
and $D(X,Y)=|\Delta(X,Y)|$. Thus $D$ counts discrepancies between the two labeled order
types. Its definition involves only the endpoints.

\paragraph{The starting configuration.}
The following table specifies six blocks. In row $r$, $s_r$ is the first label and
$b_{r,j}$ is the entry at position $j$, indexed from zero.
\begin{center}
\begin{tabular}{@{}rrl@{}}
\toprule
$r$ & $s_r$ & Entries $b_{r,0},b_{r,1},\ldots$ \\
\midrule
0 & 0  & $0$ \\
1 & 1  & $0,2,11,51,256$ \\
2 & 6  & $0,9,11,71,73,82,692,694,703,743$ \\
3 & 16 & $0,40,49,51,661,670,672,732,734,743$ \\
4 & 26 & $0,205,245,254,256$ \\
5 & 31 & $0$ \\
\bottomrule
\end{tabular}
\end{center}
Set $p_{s_r+j}=(10^5r+j,\,-10^5r^2+j+b_{r,j})$ for each listed entry,
with two overrides: $p_6=(200000,-400010)$ and $p_7=(200001,-399988)$.
The resulting configuration $P=(p_i)_{i\in I}$ is in general position.

\paragraph{The optimization problem.}
Write $X[S]=\{x_i:i\in S\}$. Let $\mathcal H(P)$ be the family of seven-element
subsets $S\subset I$ for which all seven points of $P[S]$ are vertices of their convex hull.
For this instance $|\mathcal H(P)|=196$, and every member contains the core
$C=\{6,7,10,11\}$. Minimize $D(P,Q)$ over all labeled configurations $Q$ in general
position subject to
\[
 \chi_Q(t)=\chi_P(t)\quad(t\in\tbinom C3),
 \qquad |\operatorname{vert}(\operatorname{conv}Q[S])|<7\quad(S\in\mathcal H(P)).
\]
All 32 points may move. The second condition permits new convex seven-point subsets.

\begin{theorem}\label{thm:exact-distance}
The minimum is $17$. Every minimizer $Q$ has the same discrepancy set,
\[
 \Delta(P,Q)=\bigl\{\{10,11,j\}:j\in\{0,1,2,3,4,5,9\}\cup\{16,\ldots,25\}\bigr\}.
\]
One minimizer is given by $q_{10}=p_{11}+(-1/5,11/10)$ and $q_i=p_i$ for $i\ne10$.
\end{theorem}

\begin{corollary}\label{cor:heptagon-free}
Every core-preserving configuration $Q$ in general position containing no convex
seven-point subset satisfies $D(P,Q)\ge18$.
\end{corollary}
\noindent Indeed, the labels $\{10,11,12,13,16,17,20\}$ form a convex heptagon in the
displayed minimizer. Convexity is determined by the triple orientations, so the same
labels form a convex heptagon in every minimizer.

\section{Proof of Theorem~\ref*{thm:exact-distance}}\label{sec:proof}
Write $x_t=1$ if the orientation of triple $t$ differs between $P$ and a feasible
configuration $Q$, and $x_t=0$ otherwise. Then $x_t=0$ for $t\subset C$ and
$D(P,Q)=\sum_t x_t$. The proof uses integer inequalities in these variables.
The accompanying files \texttt{weights.json} and \texttt{verify.py} supply the
rows and check their validity. We give the geometric justification for the checks below.

\paragraph{The family to be destroyed.}
To enumerate $\mathcal H(P)$ directly, sort each seven-set by increasing
$x$-coordinate (these are distinct in $P$). Scan in each direction to construct
a hull chain, deleting its last vertex while the last two vertices and the
incoming point make a non-left turn. The sum of the two chain lengths minus
two is the hull size. Among all $\binom{32}{7}=3{,}365{,}856$ sets, exactly
196 have hull size seven, and all 196 contain $C$. Thus the verifier recovers
the full family by testing $C\cup E$ for the $\binom{28}{3}$ possible outer
triples $E$. Its test requires an outgoing supporting edge at each vertex,
oriented with all other points to its left.

\paragraph{Cover inequalities.}
A row specifies a set $R$ of triples and an integer $b>0$. For each original
heptagon in counterclockwise order, the verifier tests whether the signs on
$R\cup\binom C3$ certify that order. A triangle is certified by its orientation.
For a longer cycle, delete a vertex $v$ between $a$ and $c$, writing $u$ for
the predecessor of $a$ and $w$ for the successor of $c$. The test accepts
if some deletion gives a certified shorter cycle and the triples
$(a,v,c),(u,a,v),(v,c,w)$ all have recorded signs. Those signs are positive
in the original cycle. If they persist, $v$ lies beyond edge $ac$ of the
shorter polygon and to the left of both neighboring directed edges. The edges
visible from an exterior point form a consecutive chain on a convex polygon.
Since $ac$ is visible and neither neighbor is, insertion replaces exactly
$ac$ by $av,vc$. This proves the test sound by induction.

For each accepted cycle $S$, destroying its convexity therefore requires a
flipped triple in $R$ contained in $S$. From each flipped triple in $R$ choose
one of its labels outside $C$, which exists since core signs are fixed.
The chosen labels meet every accepted outer triple $S\setminus C$. If their
family is $\mathcal E$, its minimum hitting-set size $\tau(\mathcal E)$
is thus at most $\sum_{t\in R}x_t$. The verifier checks $\tau(\mathcal E)\ge b$
by the exact recursion
\[
 \tau(\varnothing)=0,\qquad
 \tau(\mathcal E)=1+\min_{v\in E}
 \tau(\{F\in\mathcal E:v\notin F\})\quad(E\in\mathcal E).
\]
Indeed every hitting set meets $E$. This validates each row $\sum_{t\in R}x_t\ge b$.

\paragraph{Five-point inequalities.}
Fix an anchor $i$ and let $[ab]=\det(p_a-p_i,p_b-p_i)$, with the same notation
at any other configuration. For distinct $a,b,c,d$ outside $i$,
\[
 [ab][cd]-[ac][bd]+[ad][bc]=0.
\]
Each row designates one of these six brackets as its target $t_0$ (a triple
including $i$). Using the signs at $P$, the verifier checks that flipping
only this bracket would make all three signed terms agree in sign. The identity
excludes that pattern in general position. Consequently
$-x_{t_0}+\sum_{t\ne t_0}x_t\ge0$, with the sum over the other five brackets.

\paragraph{Lower bound and attaining configuration.}
Index the verified rows by $r$, writing them as $a_r x\ge b_r$ with positive
integer weights $w_r$. Put $L_t=\sum_r w_r a_{rt}$. For the 46 cover rows
and 90 five-point rows, exact summation gives
\[
 B=\sum_r w_rb_r=16{,}999{,}988,\qquad
 M=\max_{t\not\subset C}L_t=1{,}000{,}000.
\]
Hence $B\le\sum_t L_tx_t\le M D(P,Q)$. Since $B>16M$, the distance is at
least 17.

For the reverse inequality, set $q_{10}=p_{11}+(-1/5,11/10)$, keeping all
other labels at their original positions. Multiplying the endpoint coordinates
by ten makes every determinant test integral. Comparing all $\binom{32}{3}$
triples verifies general position and gives exactly the discrepancies
\[
 T=\bigl\{\{10,11,j\}:j\in\{0,1,2,3,4,5,9\}\cup\{16,\ldots,25\}\bigr\}.
\]
No member of $T$ is a core triple. The supporting-edge test rejects all 196
original heptagons at this endpoint. Thus the endpoint is feasible and has
distance $|T|=17$.

\paragraph{Uniqueness of the discrepancy set.}
Suppose now that $D(P,Q)=17$. The difference between the upper and lower
estimates for the weighted sum has the exact decomposition
\[
 12=17M-B=
 \sum_{t\not\subset C}(M-L_t)x_t+\sum_r w_r(a_rx-b_r).
\]
Every summand is a nonnegative integer. A flipped triple must therefore
satisfy $L_t\ge M-12$, leaving 237 possible triples. Moreover every row
of weight greater than 12 is tight.

We first shrink the possible support using the same five-point identity.
Let $U$ denote the current possible set and take a candidate $\{i,b,c\}$.
With anchor $i$, choose $d,e$ such that the triples for $[bd],[cd],[be],[ce]$
and $[de]$ all lie outside $U$. If
$[bd][cd][be][ce]<0$ at $P$, the two products $[bd][ce]$ and $[be][cd]$
have opposite signs. Their signs persist at $Q$, so the sign of their difference
is fixed. The identity
\[
 [bc][de]=[bd][ce]-[be][cd]
\]
then fixes the sign of $[bc]$ as well, since $[de]$ cannot flip. We may
delete the candidate. Testing all three possible anchors and all eligible
pairs $d,e$ in simultaneous rounds reduces the support from 237 to 71 and
then to 68, at which point it stabilizes.

Finally restrict the tight rows of weight greater than 12 to the 68 surviving
columns to obtain a matrix $A$. Both $x$ and the known feasible vector
$\mathbf 1_T$ satisfy these rows with equality, hence
$A(x-\mathbf 1_T)=0$. Row reduction modulo 1009 gives rank 54 and produces
unit rows for 53 columns, including every column in $T$. For each $t\in T$
we obtain $x_t-1\equiv0\pmod{1009}$, hence $x_t=1$ because $x_t$ is binary.
These 17 forced flips exhaust the distance budget. Thus every minimizer has
discrepancy set $T$.\hfill$\square$

\paragraph{Reproduction.}
From the directory containing the supplementary scripts and weight file, run
\texttt{python3 count\_family.py} to enumerate all seven-sets and
\texttt{python3 verify.py} to check Theorem~\ref{thm:exact-distance}
and the witness in Corollary~\ref{cor:heptagon-free}. Both programs use only the
Python standard library. The first reports 196 convex seven-sets, all containing
the core. The second reads \texttt{weights.json}, verifies the weighted bound
and the attaining endpoint, and checks that all 17 witness triples are forced.

\paragraph{Computational methods and AI assistance.}
The author directed the investigation of this configuration and chose to
focus the article on what can be proved for this instance. The author used
OpenAI's ChatGPT to explore proof strategies, develop the computer-assisted
proof and its weighted certificate, and write code for the enumeration and
certificate checks. The supplementary scripts check the counts, the optimum
and the forced triples using exact arithmetic.

\section*{Declaration of generative AI and AI-assisted technologies in the manuscript preparation process}
The author used OpenAI's ChatGPT to organize the exposition and to draft
and revise the English text, including the presentation of the proof.
The author reviewed the manuscript, made the final presentation decisions,
and takes responsibility for its content.

\end{document}